\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=29mm,right=29mm,top=30mm,bottom=30mm]{geometry}
\usepackage{amssymb,microtype,booktabs,array,xcolor,graphicx}
\usepackage{hyperref}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{refred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\hypersetup{colorlinks=true,citecolor=citeblue,linkcolor=refred,urlcolor=urlgreen,
 bookmarksnumbered=true,pdfdisplaydoctitle=true,
 pdftitle={Six series of Sun for 1/pi with cubes of trinomial coefficients},
 pdfauthor={Vedran Mendusic and Santiago Pineda Montoya}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}

\newcommand{\dd}{\mathrm{d}}
\newcommand{\Om}{\Omega}
\newcommand{\dv}{\operatorname{div}_Z}
\newcommand{\La}{\Lambda}
\allowdisplaybreaks[1]
\title[Six series of Sun for $1/\pi$]{Six series of Sun for $1/\pi$ with cubes of trinomial coefficients}
\author{Vedran Men\dj{}u\v{s}i\'c}
\address[V.~Men\dj{}u\v{s}i\'c]{Independent researcher, Croatia}
\author{Santiago Pineda Montoya}
\address[S.~Pineda Montoya]{Independent researcher, Medell\'in, Colombia}
\email[S.~Pineda Montoya]{sapinedamoscience@gmail.com}
\date{25 December 2026}
\begin{document}
\begin{abstract}
Three of the series for $1/\pi$ conjectured by Z.-W.~Sun have summands that contain the cube of a generalized central trinomial coefficient, and each of them has a companion whose weight is a polynomial of degree five. The three series with linear weights were proved by K.-H.~Nguyen-Dang by means of hypergeometric reductions and modular equations, and a public note then derived them from eight rational curves on a double integral. Complete proofs along the second route are given here, and the three companions are proved by the same mechanism. The sums are written as integrals over a strip, of functions with poles of order at most five along a conic; an explicit vector field has this function as its divergence, and its flux through the boundary of the strip is concentrated at two corners. Passing from the linear weight to the weight of degree five changes the vector field, but only three rational numbers enter the value. All identities are identities between rational functions and are verified by a program in exact arithmetic.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction and main results}\label{s:intro}
For integers $b$ and $c$ the generalized central trinomial coefficient $T_n(b,c)$ is the coefficient of $X^n$ in $(X^2+bX+c)^n$. Among the series for $1/\pi$ that Z.-W.~Sun found numerically in 2011 there are three of the shape
\begin{equation}\label{eq:shape}
\sum_{n=0}^{\infty}V(n)\,\frac{T_n(b,c)^3}{m^n}=\frac{C}{\pi}
\end{equation}
with a linear polynomial $V$; they form Conjecture~VI of \cite{Sun14,SunList} and are labelled (VI1)--(VI3). Ten years later Sun observed that each of them has a companion with the same parameters $(b,c,m)$, in which $V$ is $n^3$ times a quadratic polynomial; these are the series (VI1S)--(VI3S) of \cite[Conjecture~7.6]{Sun21}. The purpose of the following pages is to prove the six identities with all details.

\subsection{The theorems}\label{ss:results}
The first theorem contains the three series with linear weights, the second one their companions. In all six cases $c$ is a square.

\begin{mainthm}[The series (VI1), (VI2), (VI3)]\label{t:A}
One has
\begin{align}
\sum_{n=0}^{\infty}(66n+17)\,\frac{T_n(10,11^2)^3}{(2^{11}3^3)^n}&=\frac{540\sqrt2}{11\pi},\label{eq:VI1}\\
\sum_{n=0}^{\infty}(126n+31)\,\frac{T_n(22,21^2)^3}{(-80)^{3n}}&=\frac{880\sqrt5}{21\pi},\label{eq:VI2}\\
\sum_{n=0}^{\infty}(3990n+1147)\,\frac{T_n(62,95^2)^3}{(-288)^{3n}}&=\frac{432\,(195\sqrt{14}+94\sqrt2)}{95\pi}.\label{eq:VI3}
\end{align}
\end{mainthm}

Theorem~\ref{t:A} is due to Nguyen-Dang \cite{ND}; the proof given below is a different one and follows the public note \cite{Atlas}. The relation between the three texts is described in Section~\ref{ss:earlier}.

\begin{mainthm}[The companions (VI1S), (VI2S), (VI3S)]\label{t:B}
One has
\begin{equation}\label{eq:VI1S}
\sum_{n=1}^{\infty}n^3\bigl(5939142726\,n^2-50217677843\,n+47679239989\bigr)\frac{T_n(10,11^2)^3}{(2^{11}3^3)^n}=\frac{125366398162515\sqrt2}{644204\,\pi},
\end{equation}
\begin{multline}\label{eq:VI2S}
\sum_{n=1}^{\infty}n^3\bigl(182075646906594\,n^2-658193121766971\,n+498776294291290\bigr)\frac{T_n(22,21^2)^3}{(-80)^{3n}}\\
=-\frac{317993969514116005\sqrt5}{64827\,\pi},
\end{multline}
and
\begin{multline}\label{eq:VI3S}
\sum_{n=1}^{\infty}n^3\bigl(29814661986490996566930\,n^2-138270524135932079678425\,n\\
+91756685418870140080439\bigr)\frac{T_n(62,95^2)^3}{(-288)^{3n}}\\
=-\frac{9\,\bigl(2778571005723952224834213458\sqrt2+2335639592156477133727790625\sqrt{14}\bigr)}{30008125\,\pi}.
\end{multline}
\end{mainthm}

All six series converge absolutely and geometrically; the ratios of convergence are $16/27$, $64/125$ and $343/512$ (Table~\ref{tab:par}). The constants on the right of \eqref{eq:VI1S}--\eqref{eq:VI3S} are those printed in \cite[Conjecture~7.6]{Sun21}.

\subsection{Earlier work}\label{ss:earlier}
The results are compared with the following ones.

\smallskip\noindent\emph{The conjectures.} According to the list \cite{SunList}, the series (VI1)--(VI3) were found in October 2011; they are stated in \cite[Section~5]{Sun14}, and they are still presented as open problems in the slides \cite{SunTalk} of May 2026. The companions were stated in \cite[Conjecture~7.6]{Sun21}. Several of Sun's series with $\binom{2n}{n}^2T_n(b,c)$ or with $\binom{2n}{n}T_n(b,c)^2$ in place of $T_n(b,c)^3$ were proved earlier by Chan, Wan and Zudilin \cite{CWZ13} and by Zudilin \cite{Zud14} with the help of generating functions of Legendre polynomials. For the cubes, van Hoeij, van Straten and Zudilin \cite[Theorem~5]{vHvSZ25} expressed the generating function of $P_n(y)^3$ as a Hadamard product, and they point out that the methods available for the other families do not seem to extend to it.

\smallskip\noindent\emph{The first proof.} Nguyen-Dang \cite{ND} proved \eqref{eq:VI1}, \eqref{eq:VI2} and \eqref{eq:VI3} in October 2026. He writes the generating function of $T_n(h,\frac14)^3$ as a double integral of beta type (the integral of Proposition~\ref{p:double} below), reduces it on two rational curves of the parameter plane to quadratic expressions in complete elliptic integrals, obtains the linear weights from a first-order identity for a derivative transverse to the curves, and concludes with classical modular equations of degrees $3$, $5$ and $7$.

\smallskip\noindent\emph{The proof by fluxes.} The public repository \cite{Atlas} is a collection of series for $1/\pi$ with notes written in Chinese; it does not name an author, and its notes were added between 20 and 23 December 2026. The note \texttt{sun\_vi\_square\_zh.md} contains a complete proof of \eqref{eq:VI1}--\eqref{eq:VI3}. It credits \cite{ND} with the first proofs, takes the double integral and the three parameter points from \cite{ND}, performs the change of variables that leads to the strip, and derives the three values from a divergence formula for the fields attached to two or three rational curves and from a formula for the flux through a corner. For the linear weights, Sections~\ref{s:double}--\ref{s:cert} follow that note: the substitution of Proposition~\ref{p:double}, the divergence formula of Lemma~\ref{l:div}\,(iii), the corner formula \eqref{eq:phi}, the eight curves of Table~\ref{tab:curves}, and the functions $K_0$ and the constants $k_i$ of Proposition~\ref{p:base} are taken from it. A second note of the collection, \texttt{sun\_primed\_S\_zh.md}, states that the series of \cite[Conjectures~7.1--7.9]{Sun21} follow from the linear ones, with four corrections of misprints that do not concern type~VI; for the three companions it describes the method, namely the expansion of the weight of degree five in the densities and the determination of the constants of the curves by linear elimination, and for (VI2S) it gives the two constants, which agree with those of Table~\ref{tab:const} after the change of normalisation of the pairs $(H,\delta)$.

\smallskip\noindent\emph{What is done here.} The three evaluations of Theorem~\ref{t:A} are due to \cite{ND}, and the certificates of their proof by fluxes to \cite{Atlas}; no priority is claimed for them. For Theorem~\ref{t:A} the present text adds the analytic justification of that proof: the passage from the series to the integral over the strip, the differentiation under the integral sign and the evaluation of the boundary terms are proved in full (Proposition~\ref{p:double}, Lemmas~\ref{l:weights} and~\ref{l:flux}). For Theorem~\ref{t:B}, whose statements are announced in \cite{Atlas} as described above, the flux lemma is proved for vector fields with poles of arbitrary order along the conic, the densities that correspond to an arbitrary polynomial weight are computed by a recursion (Lemma~\ref{l:weights}), and the vector fields for the three weights of degree five are determined and printed (Proposition~\ref{p:comp} and Appendix~\ref{s:appendix}); these fields were computed here and were not taken from \cite{Atlas}. The method is the real-variable counterpart of the one used in \cite{MP6} for the series with $\binom{2n}{n}T_n(b,c)^2$, where the integrals are taken over a torus and the boundary terms are replaced by integers.

\subsection{Method of proof}\label{ss:method}
Write $c=\kappa^2$. By homogeneity the sum in \eqref{eq:shape} is the value at a point $(h,w)$ of $V(\theta)G$, where
\[
G(h,w)=\sum_{n=0}^{\infty}T_n\bigl(h,\tfrac14\bigr)^3w^n,\qquad \theta=w\frac{\partial}{\partial w}.
\]
The function $G$ is an integral over the cube $[0,\pi]^3$; one integration is elementary, and two changes of variables turn the remaining double integral into
\[
G=\frac{R}{\pi^2}\int_0^1\!\!\int_0^\infty\frac{\dd x\,\dd u}{Z},\qquad Z^2=u(1-u)\,x(x+1)\,(x+L(u)),
\]
with a number $R$ and a quadratic polynomial $L$ that depend on the point (Section~\ref{s:double}). The operator $V(\theta)$ acts on $L$ only, so that the sum becomes the integral of $Z^{-1}\sum_jc_j(u)(x+L)^{-j}$ with polynomials $c_j$. Section~\ref{s:fields} studies vector fields $(U,W)$ on the strip for which $U/Z$ and $W/Z$ have a divergence of this form. They are built from three kinds of pieces: two kinds with poles along the conic $x+L(u)=0$, and one kind with a simple pole along a curve $x=r(u)$ on which $Z^2$ is a negative constant times a square. The flux lemma (Lemma~\ref{l:flux}) shows that the integral of the divergence is a sum of contributions of those curves that pass through one of the corners $(0,0)$ and $(1,0)$ of the strip, each contribution being the constant of the curve times an explicit square root. Section~\ref{s:cert} contains the curves and the fields: for the linear weights they are small and are checked by hand; for the weights of degree five the coefficients of the fields are found by solving linear equations over $\Q$, and only the constants of the curves are needed. Figure~\ref{fig:dep} shows the dependencies.

\begin{figure}[ht]
\centering
\includegraphics[width=0.96\textwidth]{figures/dependencies.pdf}
\caption{Dependencies between the results. Shaded boxes are results taken from other sources, dashed boxes contain the steps verified by computation (Section~\ref{s:code}), and thick boxes are the main theorems.}\label{fig:dep}
\end{figure}

\subsection{Organisation and conventions}\label{ss:org}
Section~\ref{s:double} proves the integral representation and computes the densities of a polynomial weight. Section~\ref{s:fields} contains the divergence formulas and the flux lemma. Section~\ref{s:cert} gives the curves and the vector fields, Section~\ref{s:proofs} the proofs of Theorems~\ref{t:A} and~\ref{t:B}, Section~\ref{s:remarks} some remarks, and Section~\ref{s:code} describes the programs. Throughout, $P=u(1-u)$, $g=x+L$, the strip is $\Om=(0,1)\times(0,\infty)$, a prime denotes the derivative with respect to $u$, and square roots of positive numbers are positive. The letter $V$ is reserved for the weight of a series.

\section{A double integral for the generating function}\label{s:double}
The three trinomial coefficients are first made to depend on two parameters only. For $c=\kappa^2$ with $\kappa>0$ and a sign $\varepsilon$ one has $T_n(b,\kappa^2)=(2\varepsilon\kappa)^nT_n(\varepsilon b/(2\kappa),\frac14)$, because $(X^2+bX+\kappa^2)^n$ becomes $(2\varepsilon\kappa)^{2n}(Y^2+\frac{\varepsilon b}{2\kappa}Y+\frac14)^n$ under $X=2\varepsilon\kappa Y$. Hence
\begin{equation}\label{eq:reduce}
\sum_{n=0}^{\infty}V(n)\frac{T_n(b,\kappa^2)^3}{m^n}=\sum_{n=0}^{\infty}V(n)\,T_n\bigl(h,\tfrac14\bigr)^3w^n,\qquad h=\frac{\varepsilon b}{2\kappa},\quad w=\frac{(2\varepsilon\kappa)^3}{m}.
\end{equation}
The sign $\varepsilon$ is chosen so that the point $(h,w)$ fits the next proposition; the choices are recorded in Table~\ref{tab:par}.

\subsection{The integral}\label{ss:integral}
The following statement is the double integral of \cite[Section~2]{ND} in the normalisation of \cite{Atlas}; a proof is included because the positivity statements in it are used later.

\begin{proposition}\label{p:double}
Let $h,z\in(-1,1)$ and put
\begin{equation}\label{eq:wst}
w=\frac{z}{(h^2-1)(1+hz)},\quad s=\frac{4z(1+hz)}{(1+h)(1+z)^2},\quad t=-\frac{4z(1+hz)}{(1-h)(1-z)^2},\quad R=\frac{1+hz}{\sqrt{1-z^2}} .
\end{equation}
Assume that $|w|(1+|h|)^3<1$. Then $s<1$, $t<1$, the series $G(h,w)=\sum_{n\ge0}T_n(h,\frac14)^3w^n$ converges absolutely, and
\begin{equation}\label{eq:double}
G(h,w)=\frac{R}{\pi^2}\int_0^1\!\!\int_0^1\frac{\dd u\,\dd v}{\sqrt{u(1-u)\,v(1-v)\,(1-suv)\,\bigl(1-t(1-u)(1-v)\bigr)}} .
\end{equation}
The same formula holds with $s$ and $t$ exchanged.
\end{proposition}

\begin{proof}
\emph{Step 1.} The coefficient $T_n(h,\frac14)$ is the constant term of $(X+h+\frac1{4X})^n$; on the circle $X=\frac12e^{\mathrm i\vartheta}$ one has $X+\frac1{4X}=\cos\vartheta$, so that
\[
T_n\bigl(h,\tfrac14\bigr)=\frac1\pi\int_0^\pi(h+\cos\vartheta)^n\,\dd\vartheta,\qquad\bigl|T_n\bigl(h,\tfrac14\bigr)\bigr|\le(1+|h|)^n .
\]
Since $|w|(1+|h|)^3<1$, the series for $G$ converges absolutely, the geometric series below converges uniformly on the cube, and
\[
G(h,w)=\frac1{\pi^3}\int_{[0,\pi]^3}\frac{\dd\vartheta_1\,\dd\vartheta_2\,\dd\vartheta_3}{1-w\prod_{j=1}^3(h+\cos\vartheta_j)} .
\]
\emph{Step 2.} For real numbers $p>|q|$ one has $\frac1\pi\int_0^\pi(p-q\cos\vartheta)^{-1}\dd\vartheta=(p^2-q^2)^{-1/2}$. Write $X_j=\cos\vartheta_j$ and $a=w(h+X_1)(h+X_2)$. Then $|a|(1+|h|)\le|w|(1+|h|)^3<1$, so that $p=1-ah$ and $q=a$ satisfy $p>|q|$, and the integration over $\vartheta_3$ gives $(D_+D_-)^{-1/2}$ with
\[
D_\pm=1-a(h\pm1)=1-w(h\pm1)(h+X_1)(h+X_2)>0 .
\]
\emph{Step 3.} Put $J(y)=1+z(1-2y)$, so that $J\ge1-|z|>0$ on $[0,1]$, and substitute
\[
X_1=\frac{z+1-2u}{J(u)},\qquad X_2=\frac{z+1-2v}{J(v)} .
\]
Since $J(u)-(z+1-2u)=2u(1-z)$ and $J(u)+(z+1-2u)=2(1+z)(1-u)$,
\[
1-X_1^2=\frac{\bigl(J(u)-(z+1-2u)\bigr)\bigl(J(u)+(z+1-2u)\bigr)}{J(u)^2}=\frac{4u(1-u)(1-z^2)}{J(u)^2},
\]
and, since $J'(u)=-2z$,
\[
\frac{\dd X_1}{\dd u}=\frac{-2J(u)+2z\,(z+1-2u)}{J(u)^2}=\frac{-2-2z+4zu+2z^2+2z-4zu}{J(u)^2}=-\frac{2(1-z^2)}{J(u)^2}.
\]
Thus $u\mapsto X_1$ is a decreasing bijection of $[0,1]$ onto $[-1,1]$ and
\[
\dd\vartheta_1=\frac{|\dd X_1|}{\sqrt{1-X_1^2}}=\frac{\sqrt{1-z^2}\;\dd u}{J(u)\sqrt{u(1-u)}},
\]
The same two formulas with $(X_2,v)$ in place of $(X_1,u)$ give
\[
\dd\vartheta_2=\frac{\sqrt{1-z^2}\;\dd v}{J(v)\sqrt{v(1-v)}},
\]
and $v\mapsto X_2$ is a decreasing bijection of $[0,1]$ onto $[-1,1]$.

\emph{Step 4.} With $w$, $s$, $t$ as in \eqref{eq:wst} the following two identities between rational functions of $h,z,u,v$ hold:
\begin{align}
J(u)J(v)\,D_-&=\frac{(1+z)(1-z^2)}{1+hz}\,(1-suv),\label{eq:Dm}\\
J(u)J(v)\,D_+&=\frac{(1-z)(1-z^2)}{1+hz}\,\bigl(1-t(1-u)(1-v)\bigr).\label{eq:Dp}
\end{align}
To prove \eqref{eq:Dm}, note that $w(h-1)=z/\bigl((1+h)(1+hz)\bigr)$ and
\begin{gather*}
h+X_1=\frac{hJ(u)+z+1-2u}{J(u)}=\frac{(1+h)(1+z)-2u(1+hz)}{J(u)},\\
h+X_2=\frac{(1+h)(1+z)-2v(1+hz)}{J(v)} .
\end{gather*}
Hence
\begin{align*}
J(u)J(v)\,D_-&=J(u)J(v)-\frac{z\,\bigl((1+h)(1+z)-2u(1+hz)\bigr)\bigl((1+h)(1+z)-2v(1+hz)\bigr)}{(1+h)(1+hz)}\\
&=(1+z)^2-2z(1+z)(u+v)+4z^2uv\\
&\qquad-\frac{z(1+h)(1+z)^2}{1+hz}+2z(1+z)(u+v)-\frac{4z(1+hz)\,uv}{1+h}\\
&=(1+z)^2\Bigl(1-\frac{z(1+h)}{1+hz}\Bigr)+4uv\Bigl(z^2-\frac{z(1+hz)}{1+h}\Bigr)\\
&=\frac{(1+z)^2(1-z)}{1+hz}-\frac{4z(1-z)}{1+h}\,uv ,
\end{align*}
because $1+hz-z(1+h)=1-z$ and $z(1+h)-(1+hz)=-(1-z)$. This is the right side of \eqref{eq:Dm}, since $(1+z)(1-z^2)=(1+z)^2(1-z)$ and $(1+z)(1-z^2)\,s/(1+hz)=4z(1-z)/(1+h)$. For \eqref{eq:Dp} write $u'=1-u$, $v'=1-v$. Then $w(h+1)=z/\bigl((h-1)(1+hz)\bigr)$, $J(u)=(1-z)+2zu'$ and
\[
(1+h)(1+z)-2u(1+hz)=(h-1)(1-z)+2u'(1+hz),
\]
so that
\begin{align*}
J(u)J(v)\,D_+&=\bigl((1-z)+2zu'\bigr)\bigl((1-z)+2zv'\bigr)\\
&\qquad-\frac{z\,\bigl((h-1)(1-z)+2u'(1+hz)\bigr)\bigl((h-1)(1-z)+2v'(1+hz)\bigr)}{(h-1)(1+hz)}\\
&=(1-z)^2\Bigl(1-\frac{z(h-1)}{1+hz}\Bigr)+4u'v'\Bigl(z^2-\frac{z(1+hz)}{h-1}\Bigr)\\
&=\frac{(1-z)^2(1+z)}{1+hz}+\frac{4z(1+z)}{1-h}\,u'v' ,
\end{align*}
where the terms with $u'+v'$ have cancelled as before, $1+hz-z(h-1)=1+z$ and $z(h-1)-(1+hz)=-(1+z)$. This is the right side of \eqref{eq:Dp}, since $(1-z)(1-z^2)=(1-z)^2(1+z)$ and $-(1-z)(1-z^2)\,t/(1+hz)=4z(1+z)/(1-h)$. The left sides are positive by Steps~2 and~3 and the first factors on the right are positive; hence $1-suv>0$ and $1-t(1-u)(1-v)>0$ on the closed square, and the values at $u=v=1$ and at $u=v=0$ give $s<1$ and $t<1$. Multiplying \eqref{eq:Dm} and \eqref{eq:Dp} and taking positive square roots gives
\[
J(u)J(v)\sqrt{D_+D_-}=\frac{(1-z^2)^{3/2}}{1+hz}\sqrt{(1-suv)\bigl(1-t(1-u)(1-v)\bigr)},
\]
and inserting this and Step~3 into the double integral that remains after Step~2 gives \eqref{eq:double}. The substitution $(u,v)\mapsto(1-u,1-v)$ exchanges $s$ and $t$ in the integrand, which proves the last statement.
\end{proof}

\subsection{The strip}\label{ss:strip}
The inner integral is now brought to a form in which the parameters enter through one polynomial. Let $\sigma,\tau<1$ be real numbers and put
\begin{equation}\label{eq:L}
L(u)=(1-\sigma u)(1-\tau+\tau u) .
\end{equation}
Both factors are positive on $[0,1]$, since they are linear and positive at the two ends. Let
\begin{equation}\label{eq:Z}
P=u(1-u),\qquad g=x+L(u),\qquad Z=\sqrt{P\,x\,(x+1)\,g}\qquad\text{on }\ \Om=(0,1)\times(0,\infty) .
\end{equation}

\begin{lemma}\label{l:strip}
For $0<u<1$,
\[
\int_0^1\frac{\dd v}{\sqrt{v(1-v)(1-\sigma uv)\bigl(1-\tau(1-u)(1-v)\bigr)}}=\int_0^\infty\frac{\dd x}{\sqrt{x(x+1)(x+L(u))}} .
\]
Consequently, in the situation of Proposition~\ref{p:double} and with $(\sigma,\tau)=(s,t)$ or $(\sigma,\tau)=(t,s)$,
\begin{equation}\label{eq:Gstrip}
G(h,w)=\frac{R}{\pi^2}\int_0^1\!\!\int_0^\infty\frac{\dd x\,\dd u}{Z} .
\end{equation}
\end{lemma}

\begin{proof}
Let $\gamma=1-\tau+\tau u>0$ and substitute $v=\gamma/(x+\gamma)$, a decreasing bijection of $(0,\infty)$ onto $(0,1)$ with $\dd v=-\gamma(x+\gamma)^{-2}\dd x$. Then $1-v=x/(x+\gamma)$, and
\[
v(1-v)=\frac{\gamma x}{(x+\gamma)^2},\quad 1-\sigma uv=\frac{x+\gamma(1-\sigma u)}{x+\gamma}=\frac{x+L}{x+\gamma},\quad 1-\tau(1-u)(1-v)=\frac{\gamma(x+1)}{x+\gamma},
\]
the last one because $x+\gamma-\tau(1-u)x=\gamma x+\gamma$. The product of the four factors under the root is therefore $\gamma^2x(x+1)(x+L)(x+\gamma)^{-4}$, and the first statement follows. The second one is \eqref{eq:double} with the inner integral replaced.
\end{proof}

\subsection{Polynomial weights}\label{ss:weights}
The parameter $h$ is now fixed and $z$ varies. By \eqref{eq:wst}, $\dd w/\dd z=(h^2-1)^{-1}(1+hz)^{-2}$, so that
\begin{equation}\label{eq:theta}
\theta=w\frac{\partial}{\partial w}=z(1+hz)\frac{\partial}{\partial z},\qquad \varrho:=\frac{\theta R}{R}=hz+\frac{z^2(1+hz)}{1-z^2} .
\end{equation}
The pair $(\sigma,\tau)$ is one of $(s,t)$, $(t,s)$, as functions of $z$, and $L=L(u;z)$ is defined by \eqref{eq:L}; thus $\theta L$ is a polynomial in $u$ of degree at most two whose coefficients are rational functions of $z$.

\begin{lemma}\label{l:weights}
Let $h,z_0\in(-1,1)$ satisfy the hypothesis of Proposition~\ref{p:double}. Define polynomials $c_{k,j}$ in $u$, with coefficients in $\Q(h,z)$, by $c_{0,0}=1$, $c_{k,j}=0$ for $j<0$ or $j>k$, and
\begin{equation}\label{eq:rec}
c_{k+1,j}=(\varrho+\theta)\,c_{k,j}-\bigl(j-\tfrac12\bigr)(\theta L)\,c_{k,j-1} .
\end{equation}
For a polynomial $V(n)=\sum_{k=0}^dv_kn^k$ put $c_j[V]=\sum_kv_k\,c_{k,j}$. Then, at $z=z_0$,
\begin{equation}\label{eq:SV}
\sum_{n=0}^{\infty}V(n)\,T_n\bigl(h,\tfrac14\bigr)^3w^n=\frac{R}{\pi^2}\int_0^1\!\!\int_0^\infty\Bigl(\sum_{j=0}^{d}\frac{c_j[V](u)}{g^{\,j}}\Bigr)\frac{\dd x\,\dd u}{Z} .
\end{equation}
For $V(n)=v_1n+v_0$ one has $c_0[V]=v_0+v_1\varrho$ and $c_1[V]=-\frac12v_1\,\theta L$. The degree of $c_j[V]$ is at most $2j$.
\end{lemma}

\begin{proof}
The hypothesis $|w|(1+|h|)^3<1$ is an open condition, so that it holds for $z$ in a compact neighbourhood $N$ of $z_0$; there the series for $G$ may be differentiated termwise, and the left side of \eqref{eq:SV} is $V(\theta)G$. By Proposition~\ref{p:double} the numbers $\sigma$ and $\tau$ are smaller than $1$ for $z\in N$, hence $L(u;z)>0$ on the compact set $[0,1]\times N$, and $L\ge L_*$ there for some $L_*>0$. By Lemma~\ref{l:strip}, $G=\pi^{-2}\int_\Om R\,g^{-1/2}(Px(x+1))^{-1/2}$, and only $R$ and $g$ depend on $z$. By induction on $k$,
\[
\theta^k\bigl(R\,g^{-1/2}\bigr)=R\,g^{-1/2}\sum_{j=0}^{k}c_{k,j}\,g^{-j},
\]
because $\theta(R\,c\,g^{-1/2-j})=R\,g^{-1/2-j}\bigl((\varrho+\theta)c-(j+\frac12)(\theta L)\,c\,g^{-1}\bigr)$. The coefficients $c_{k,j}$ are bounded on $[0,1]\times N$ and $g\ge x+L_*$, so that all derivatives of the integrand with respect to $z$ are bounded, uniformly on $N$, by a constant times $(Px(x+1)(x+L_*))^{-1/2}$, which is integrable over $\Om$. Differentiation under the integral sign is therefore permitted and gives \eqref{eq:SV}. The formulas for a linear weight are the case $k=1$ of \eqref{eq:rec}, and the bound for the degree follows from \eqref{eq:rec}, since $\deg\theta L\le2$.
\end{proof}

Table~\ref{tab:par} lists, for the three points of Theorems~\ref{t:A} and~\ref{t:B}, the parameters and the two densities of the linear weight. In every row $z_0$ is the solution in $(-1,1)$ of the first equation in \eqref{eq:wst}; for (VI2) the pair $(\sigma,\tau)$ is $(t,s)$, for the other two it is $(s,t)$.

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.5}
\caption{Parameters of the three points. The last column is the ratio of convergence $|w|(1+|h|)^3$.}\label{tab:par}
\begin{tabular}{@{}l c c c c c c c@{}}\toprule
 & $(b,\kappa,m)$ & $\varepsilon$ & $h$ & $w$ & $z_0$ & $(\sigma,\tau)$ & ratio\\\midrule
(VI1) & $(10,11,2^{11}3^3)$ & $1$ & $\frac5{11}$ & $\frac{1331}{6912}$ & $-\frac17$ & $\bigl(-\frac12,\frac34\bigr)$ & $\frac{16}{27}$\\
(VI2) & $(22,21,-80^3)$ & $1$ & $\frac{11}{21}$ & $-\frac{9261}{64000}$ & $\frac19$ & $\bigl(-\frac54,\frac14\bigr)$ & $\frac{64}{125}$\\
(VI3) & $(62,95,-288^3)$ & $-1$ & $-\frac{31}{95}$ & $\frac{857375}{2985984}$ & $-\frac7{25}$ & $\bigl(-\frac72,\frac9{16}\bigr)$ & $\frac{343}{512}$\\\bottomrule
\end{tabular}

\medskip
\begin{tabular}{@{}l c c c c@{}}\toprule
 & $R$ & $L$ & $c_0$ & $c_1$\\\midrule
(VI1) & $\frac{6\sqrt3}{11}$ & $\frac18(u+2)(3u+1)$ & $14$ & $-\frac34(5u-3)(6u+7)$\\
(VI2) & $\frac{10\sqrt5}{21}$ & $\frac1{16}(u+3)(5u+4)$ & $40$ & $-\frac34(6u-1)(10u+19)$\\
(VI3) & $\frac{108}{95}$ & $\frac1{32}(7u+2)(9u+7)$ & $1882$ & $-\frac{21}{16}(65u-9)(126u+67)$\\\bottomrule
\end{tabular}
\end{table}

The entries $c_0$ and $c_1$ are computed as follows. From \eqref{eq:wst},
\begin{align*}
\frac{\dd s}{\dd z}&=\frac{4\,\bigl((1+2hz)(1+z)-2z(1+hz)\bigr)}{(1+h)(1+z)^3}=\frac{4(1-z+2hz)}{(1+h)(1+z)^3},\\
\frac{\dd t}{\dd z}&=-\frac{4\,\bigl((1+2hz)(1-z)+2z(1+hz)\bigr)}{(1-h)(1-z)^3}=-\frac{4(1+z+2hz)}{(1-h)(1-z)^3},
\end{align*}
so that, by \eqref{eq:theta},
\begin{equation}\label{eq:thetast}
\begin{gathered}
\theta s=\frac{1-z+2hz}{1+z}\,s,\qquad\theta t=\frac{1+z+2hz}{1-z}\,t,\\
\theta L=-u\,(\theta\sigma)\,(1-\tau+\tau u)-(1-\sigma u)(1-u)\,\theta\tau .
\end{gathered}
\end{equation}
At the three points the two summands of $\varrho$ in \eqref{eq:theta} are $\bigl(-\frac5{77},\frac3{154}\bigr)$, $\bigl(\frac{11}{189},\frac5{378}\bigr)$ and $\bigl(\frac{217}{2375},\frac{441}{4750}\bigr)$, and \eqref{eq:thetast} gives
\begin{equation}\label{eq:thvalues}
\begin{array}{l|ccc}
 & \varrho & (\theta\sigma,\theta\tau) & \theta L\\\hline
\text{(VI1)}\rule{0pt}{3ex} & -\frac1{22} & \bigl(-\frac{13}{22},\frac{21}{44}\bigr) & \frac1{44}(5u-3)(6u+7)\\[3pt]
\text{(VI2)} & \frac1{14} & \bigl(-\frac{145}{84},\frac{19}{84}\bigr) & \frac1{84}(6u-1)(10u+19)\\[3pt]
\text{(VI3)} & \frac7{38} & \bigl(-\frac{1351}{190},\frac{603}{1520}\bigr) & \frac1{1520}(65u-9)(126u+67)
\end{array}
\end{equation}
For instance, at the first point $\theta s=-\frac12\cdot\frac{78}{77}\cdot\frac76=-\frac{13}{22}$, $\theta t=\frac34\cdot\frac{56}{77}\cdot\frac78=\frac{21}{44}$ and
\begin{align*}
\theta L&=\tfrac{13}{22}\,u\cdot\tfrac14(1+3u)-\tfrac{21}{44}\,\bigl(1+\tfrac u2\bigr)(1-u)\\
&=\tfrac1{88}\bigl(13u(1+3u)-21(2+u)(1-u)\bigr)=\tfrac1{88}\,(60u^2+34u-42)=\tfrac1{44}(5u-3)(6u+7).
\end{align*}
By Lemma~\ref{l:weights}, $c_0=v_0+v_1\varrho$ and $c_1=-\frac12v_1\,\theta L$ for the weight $v_1n+v_0$; thus $c_0=17-\frac{66}{22}=14$, $c_0=31+\frac{126}{14}=40$ and $c_0=1147+\frac{3990\cdot7}{38}=1882$, and $c_1$ is $-33$, $-63$ and $-1995$ times the last column of \eqref{eq:thvalues}, which gives the entries of the table because $\frac{33}{44}=\frac{63}{84}=\frac34$ and $\frac{1995}{1520}=\frac{21}{16}$. The program of Section~\ref{s:code} recomputes all entries from the recursion \eqref{eq:rec}.

\section{Vector fields on the strip}\label{s:fields}
In this section $L$ is an arbitrary real polynomial that is positive on $[0,1]$, and $P$, $g$, $Z$, $\Om$ are as in \eqref{eq:Z}. For a pair $(U,W)$ of differentiable functions on an open subset of $\Om$ put
\begin{equation}\label{eq:div}
\dv(U,W)=Z\Bigl(\frac{\partial}{\partial u}\frac UZ+\frac{\partial}{\partial x}\frac WZ\Bigr)=U_u+W_x-\frac{U\,(Z^2)_u+W\,(Z^2)_x}{2Z^2} .
\end{equation}
Since $Z^2=Px(x+1)g$,
\begin{equation}\label{eq:logZ}
\frac{(Z^2)_u}{Z^2}=\frac{P'}{P}+\frac{L'}{g},\qquad\frac{(Z^2)_x}{Z^2}=\frac1x+\frac1{x+1}+\frac1g .
\end{equation}

\subsection{Three kinds of fields}\label{ss:kinds}
The fields used below are linear combinations of the following ones.

\begin{definition}\label{d:curve}
An \emph{admissible curve} is a triple $(r,H,\delta)$, where $r$ and $H$ are rational functions of $u$ without poles on $[0,1]$ and $\delta$ is a positive number, such that
\begin{equation}\label{eq:curve}
P\,r\,(r+1)\,(r+L)=-\delta\,(PH)^2 ,
\end{equation}
$r<0$ on $(0,1)$, each of the numbers $r(0)$, $r(1)$ is either negative or a simple zero of $r$, and the function
\begin{equation}\label{eq:beta}
\beta=\frac{P\,H\,r'}{r\,(r+1)}
\end{equation}
has no pole on $[0,1]$. Its \emph{logarithmic field} is $\La=(U,W)$ with
\begin{equation}\label{eq:logfield}
U=\frac{PH}{x-r},\qquad W=\frac{x(x+1)\,\beta}{x-r} .
\end{equation}
\end{definition}

Relation \eqref{eq:curve} says that on the curve $x=r(u)$ the function $Z^2$ equals $-\delta(PH)^2$; the curve lies outside the strip, because $r<0$.

\begin{lemma}\label{l:div}
Let $k$ and $m$ be differentiable functions of $u$ and let $j\ge0$ be an integer.
\begin{enumerate}
\item[\textup{(i)}] $\dv\bigl(Pk\,g^{-j},0\bigr)=\bigl(Pk'+\tfrac12P'k\bigr)g^{-j}-\bigl(j+\tfrac12\bigr)PL'k\,g^{-j-1}$.
\item[\textup{(ii)}] $\dv\bigl(0,x(x+1)m\,g^{-j}\bigr)=m\Bigl(\bigl(\tfrac12-j\bigr)g^{1-j}+j(2L-1)g^{-j}-\bigl(j+\tfrac12\bigr)L(L-1)g^{-j-1}\Bigr)$.
\item[\textup{(iii)}] For an admissible curve $(r,H,\delta)$,
\[
\dv\La=-\frac\beta2+\frac{b}{2g},\qquad b=\frac{PHL'+\beta L(L-1)}{L+r} .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Here $U=Pkg^{-j}$ and $W=0$. One has $U_u=(Pk)'g^{-j}-jPkL'g^{-j-1}$, and by \eqref{eq:logZ} the last term of \eqref{eq:div} is $-\frac12P'kg^{-j}-\frac12PkL'g^{-j-1}$. The sum is the right side of (i).

(ii) Here $U=0$ and $W=x(x+1)mg^{-j}$. Then $W_x=m\bigl((2x+1)g^{-j}-jx(x+1)g^{-j-1}\bigr)$, and by \eqref{eq:logZ} the last term of \eqref{eq:div} is $-\frac m2\bigl((2x+1)g^{-j}+x(x+1)g^{-j-1}\bigr)$. Hence
\[
\dv(0,W)=m\Bigl(\bigl(x+\tfrac12\bigr)g^{-j}-\bigl(j+\tfrac12\bigr)x(x+1)g^{-j-1}\Bigr),
\]
and (ii) follows from $x+\frac12=g-L+\frac12$ and $x(x+1)=g^2-(2L-1)g+L(L-1)$.

(iii) Write $x(x+1)=(x-r)^2+(2r+1)(x-r)+r(r+1)$. Then $W=\beta\bigl((x-r)+(2r+1)+r(r+1)(x-r)^{-1}\bigr)$ and
\[
U_u+W_x=\frac{(PH)'}{x-r}+\frac{PHr'}{(x-r)^2}+\beta-\frac{\beta\,r(r+1)}{(x-r)^2}=\frac{(PH)'}{x-r}+\beta,
\]
by \eqref{eq:beta}. By \eqref{eq:logZ},
\[
-\frac{U(Z^2)_u+W(Z^2)_x}{2Z^2}=-\frac{PH}{2(x-r)}\Bigl(\frac{P'}{P}+\frac{L'}{g}\Bigr)-\frac{\beta}{2}\Bigl(\frac{2x+1}{x-r}+\frac{x(x+1)}{(x-r)\,g}\Bigr).
\]
The decompositions into partial fractions with respect to $x$,
\begin{gather*}
\frac{2x+1}{x-r}=2+\frac{2r+1}{x-r},\qquad\frac1{(x-r)g}=\frac1{L+r}\Bigl(\frac1{x-r}-\frac1g\Bigr),\\
\frac{x(x+1)}{(x-r)g}=1+\frac{r+1-L}{g}+\frac{r(r+1)}{L+r}\Bigl(\frac1{x-r}-\frac1g\Bigr),
\end{gather*}
show that $\dv\La=-\frac\beta2+\frac{A_1}{x-r}+\frac{A_2}{g}$, where
\begin{align*}
A_1&=(PH)'-\frac{PHP'}{2P}-\frac{\beta(2r+1)}{2}-\frac{PHL'+\beta\,r(r+1)}{2(L+r)},\\
A_2&=\frac{PHL'+\beta\,r(r+1)}{2(L+r)}-\frac{\beta(r+1-L)}{2}=\frac{PHL'+\beta L(L-1)}{2(L+r)} ,
\end{align*}
the last equality because $r(r+1)-(r+1-L)(L+r)=L(L-1)$. It remains to see that $A_1=0$. The logarithmic derivative of \eqref{eq:curve} is
\[
\frac{P'}{P}+\frac{r'}{r}+\frac{r'}{r+1}+\frac{r'+L'}{r+L}=\frac{2(PH)'}{PH} ;
\]
multiplying it by $\frac12PH$ and using $PHr'=\beta r(r+1)$ one obtains
\[
(PH)'=\frac{PHP'}{2P}+\frac{\beta(2r+1)}{2}+\frac{\beta\,r(r+1)}{2(r+L)}+\frac{PHL'}{2(r+L)},
\]
which is $A_1=0$.
\end{proof}

The identity in (iii) shows in particular that $b=g\,(2\dv\La+\beta)$ has no pole on $(0,1)$.

\subsection{The flux lemma}\label{ss:flux}
The next lemma evaluates the integral of a divergence. For an admissible curve $(r,H,\delta)$ and $e\in\{0,1\}$ put
\begin{equation}\label{eq:phi}
\varphi(e)=\begin{cases}\dfrac{H(e)}{\sqrt{|r'(e)|\,L(e)}}&\text{if }r(e)=0,\\[2ex] 0&\text{if }r(e)<0.\end{cases}
\end{equation}

\begin{lemma}[Flux]\label{l:flux}
Let $d\ge1$, let $K_0,\dots,K_{d-1}$ be continuously differentiable and $M_1,\dots,M_{d-1}$, $c_0,\dots,c_d$ continuous functions on $[0,1]$, let $(r_i,H_i,\delta_i)$, $1\le i\le\ell$, be admissible curves with logarithmic fields $\La_i$ and functions $\varphi_i$ as in \eqref{eq:phi}, and let $k_1,\dots,k_\ell$ be real numbers. Suppose that the field
\begin{equation}\label{eq:field}
(U,W)=\sum_{j=0}^{d-1}\bigl(PK_j\,g^{-j},0\bigr)+\sum_{j=1}^{d-1}\bigl(0,x(x+1)M_j\,g^{-j}\bigr)+\sum_{i=1}^{\ell}k_i\La_i
\end{equation}
satisfies $\dv(U,W)=\sum_{j=0}^{d}c_j(u)\,g^{-j}$ on $\Om$. Then
\begin{equation}\label{eq:flux}
\int_0^1\!\!\int_0^\infty\Bigl(\sum_{j=0}^{d}\frac{c_j(u)}{g^{\,j}}\Bigr)\frac{\dd x\,\dd u}{Z}=\pi\sum_{i=1}^{\ell}k_i\bigl(\varphi_i(1)-\varphi_i(0)\bigr) .
\end{equation}
\end{lemma}

\begin{proof}
Let $L_*>0$ be the minimum of $L$ on $[0,1]$, let $T=\sum_jc_jg^{-j}$, and let $C$ denote constants that do not depend on $u$, $x$, $\eta$. Since $g\ge x+L_*\ge L_*$, the function $T$ is bounded on $\Om$, and
\begin{equation}\label{eq:major}
\frac1Z\le\frac1{\sqrt{P}\,\sqrt{x(x+1)(x+L_*)}},\qquad\int_0^1\frac{\dd u}{\sqrt P}=\pi,\qquad I_*:=\int_0^\infty\frac{\dd x}{\sqrt{x(x+1)(x+L_*)}}<\infty .
\end{equation}
Thus $T/Z$ is integrable over $\Om$.

\emph{Step 1: a rectangle.} Fix $0<\eta<\frac12$ and $0<\epsilon<X$. On the rectangle $[\eta,1-\eta]\times[\epsilon,X]$ the function $Z$ is positive and smooth and $x-r_i(u)\ge x>0$, so that $U/Z$ and $W/Z$ are continuously differentiable there. The fundamental theorem of calculus and Fubini's theorem give
\begin{equation}\label{eq:green}
\int_\eta^{1-\eta}\!\!\int_\epsilon^X\frac TZ\,\dd x\,\dd u=\int_\epsilon^X\Bigl[\frac UZ\Bigr]_{u=\eta}^{u=1-\eta}\dd x+\int_\eta^{1-\eta}\Bigl[\frac WZ\Bigr]_{x=\epsilon}^{x=X}\dd u .
\end{equation}
\emph{Step 2: the horizontal sides.} For $\eta\le u\le1-\eta$ one has $P\ge\eta(1-\eta)$, and $-r_i(u)\ge\lambda_\eta$ for some $\lambda_\eta>0$, because $r_i$ is continuous and negative on $[\eta,1-\eta]$. The functions $M_j$ and $\beta_i$ are bounded, and $g^{-j}\le L_*^{1-j}(x+L_*)^{-1}$ for $j\ge1$. With $\lambda=\min(L_*,\lambda_\eta)$ this gives
\[
\Bigl|\frac WZ\Bigr|\le\frac{C_\eta\,x(x+1)}{(x+\lambda)\sqrt{x(x+1)(x+L_*)}}\qquad(\eta\le u\le1-\eta),
\]
which tends to $0$ as $x\to0$ and as $x\to\infty$, uniformly in $u$. Hence the last integral in \eqref{eq:green} tends to $0$ as $\epsilon\to0$ and $X\to\infty$.

\emph{Step 3: the vertical sides.} For fixed $u\in(0,1)$ the function $x\mapsto U/Z$ is bounded in absolute value by a constant times $(x(x+1)(x+L_*))^{-1/2}$, since $|K_jg^{-j}|\le CL_*^{-j}$ and $|H_i|/(x-r_i)\le C/(-r_i(u))$. It is therefore integrable over $(0,\infty)$, and we put
\[
\Phi(u)=\frac1\pi\int_0^\infty\frac{U(u,x)}{Z(u,x)}\,\dd x .
\]
Letting $\epsilon\to0$ and $X\to\infty$ in \eqref{eq:green}, with dominated convergence on the left, we obtain
\begin{equation}\label{eq:eta}
\int_\eta^{1-\eta}\!\!\int_0^\infty\frac TZ\,\dd x\,\dd u=\pi\bigl(\Phi(1-\eta)-\Phi(\eta)\bigr)\qquad(0<\eta<\tfrac12).
\end{equation}
\emph{Step 4: the corners.} As $\eta\to0$ the left side of \eqref{eq:eta} tends to the left side of \eqref{eq:flux}. It remains to compute the limits of $\Phi$ at $0$ and at $1$. By \eqref{eq:field} and \eqref{eq:logfield},
\begin{gather*}
\pi\,\Phi(u)=\sqrt P\sum_{j=0}^{d-1}K_j(u)\int_0^\infty\frac{\dd x}{g^{\,j}\sqrt{x(x+1)g}}+\sum_{i=1}^{\ell}k_i\,H_i(u)\,\Psi_i(u),\\
\Psi_i(u)=\sqrt P\int_0^\infty\frac{\dd x}{(x-r_i(u))\sqrt{x(x+1)g}} .
\end{gather*}
The first sum is at most $C\sqrt P\,I_*$ in absolute value and tends to $0$ at both ends. Let $e\in\{0,1\}$. If $r_i(e)<0$, then $-r_i\ge\lambda>0$ in a neighbourhood of $e$, so that $\Psi_i\le\sqrt P\,I_*/\lambda$ tends to $0$ at $e$. If $r_i(e)=0$, put $a=-r_i(u)$, which is positive on $(0,1)$ and tends to $0$ at $e$, and substitute $x=ay$:
\[
\Psi_i(u)=\sqrt{\frac Pa}\int_0^\infty\frac{\dd y}{(1+y)\sqrt{y\,(1+ay)\,(L(u)+ay)}} .
\]
The integrand is at most $(1+y)^{-1}(yL_*)^{-1/2}$, which is integrable, and it converges pointwise to $(1+y)^{-1}(yL(e))^{-1/2}$ as $u\to e$. By dominated convergence and $\int_0^\infty(1+y)^{-1}y^{-1/2}\dd y=\pi$ the integral tends to $\pi L(e)^{-1/2}$. Moreover $P(u)/|u-e|\to1$ and $a(u)/|u-e|\to|r_i'(e)|$, which is not zero because the zero of $r_i$ at $e$ is simple; hence $P/a\to1/|r_i'(e)|$. Altogether $H_i(u)\Psi_i(u)\to\pi\varphi_i(e)$ in both cases, so that $\Phi(u)\to\sum_ik_i\varphi_i(e)$ as $u\to e$, and \eqref{eq:flux} follows from \eqref{eq:eta}.
\end{proof}

\begin{remark}\label{r:corner}
Only curves through the corners $(u,x)=(0,0)$ and $(1,0)$ of the strip contribute to \eqref{eq:flux}. The other curves, and the pieces with poles along the conic $g=0$, are needed for the identity $\dv(U,W)=\sum_jc_jg^{-j}$, but they carry no flux.
\end{remark}

\section{The curves and the fields}\label{s:cert}
The polynomial $L$ is now one of the three polynomials of Table~\ref{tab:par}. This section contains the admissible curves and the fields to which the flux lemma is applied.

\subsection{Eight curves}\label{ss:curves}
Table~\ref{tab:curves} lists eight triples $(r,H,\delta)$: three for each of the first and the third point and two for the second one. They are the curves of the note \cite{Atlas}. In the last row
\begin{equation}\label{eq:rstar}
r_*=\frac{(u-1)(3u+1)^2(9u+7)}{16(u+1)^2},\qquad H_*=\frac{(3u+1)(5u+1)(9u+7)(9u^2+2u-3)}{(u+1)^3} .
\end{equation}

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.55}
\caption{The eight curves $x=r(u)$, with the factorisations of $r+1$ and $r+L$ that make relation \eqref{eq:curve} visible, the functions $\beta$ and $b$ of Lemma~\ref{l:div}, and the values at the ends of $[0,1]$.}\label{tab:curves}
\begin{tabular}{@{}l c c c c c@{}}\toprule
 & $r$ & $r+1$ & $r+L$ & $H$ & $\delta$\\\midrule
(VI1), $i=1$ & $-\frac32u$ & $-\frac12(3u-2)$ & $\frac18(3u-2)(u-1)$ & $3u-2$ & $\frac3{32}$\\
(VI1), $i=2$ & $-\frac12(u+2)$ & $-\frac12u$ & $\frac38(u+2)(u-1)$ & $u+2$ & $\frac3{32}$\\
(VI1), $i=3$ & $-\frac14(u+1)^2$ & $-\frac14(u-1)(u+3)$ & $\frac18u(u+3)$ & $(u+1)(u+3)$ & $\frac1{128}$\\
(VI2), $i=1$ & $-\frac14u(u+3)$ & $-\frac14(u-1)(u+4)$ & $\frac1{16}(u+3)(u+4)$ & $(u+3)(u+4)$ & $\frac1{256}$\\
(VI2), $i=2$ & $-\frac14(u+2)^2$ & $-\frac14u(u+4)$ & $\frac1{16}(u-1)(u+4)$ & $(u+2)(u+4)$ & $\frac1{256}$\\
(VI3), $i=1$ & $-\frac92u$ & $-\frac12(9u-2)$ & $\frac7{32}(9u-2)(u-1)$ & $9u-2$ & $\frac{63}{128}$\\
(VI3), $i=2$ & $-\frac12(7u+2)$ & $-\frac72u$ & $\frac9{32}(7u+2)(u-1)$ & $7u+2$ & $\frac{63}{128}$\\
(VI3), $i=3$ & $r_*$ & $\frac{(9u^2+2u-3)^2}{16(u+1)^2}$ & $\frac{u(5u+1)^2(9u+7)}{32(u+1)^2}$ & $H_*$ & $\frac1{8192}$\\\bottomrule
\end{tabular}

\medskip
\begin{tabular}{@{}l c c c c c c@{}}\toprule
 & $\beta$ & $b$ & $r(0)$ & $r(1)$ & $\varphi(0)$ & $\varphi(1)$\\\midrule
(VI1), $i=1$ & $2(u-1)$ & $\frac14(u-3)(u+1)(3u-2)$ & $0$ & $-\frac32$ & $-\frac43\sqrt6$ & $0$\\
(VI1), $i=2$ & $2(u-1)$ & $\frac14(u+2)(3u^2-6u-1)$ & $-1$ & $-\frac32$ & $0$ & $0$\\
(VI1), $i=3$ & $8u$ & $(u+3)(3u^2-u+1)$ & $-\frac14$ & $-1$ & $0$ & $0$\\
(VI2), $i=1$ & $4(2u+3)$ & $\frac14(u+3)(u+4)(10u-1)$ & $0$ & $-1$ & $16$ & $0$\\
(VI2), $i=2$ & $8(u-1)$ & $\frac12(u+4)(5u^2-8u-3)$ & $-1$ & $-\frac94$ & $0$ & $0$\\
(VI3), $i=1$ & $2(u-1)$ & $\frac1{16}(9u-2)(7u^2-14u-9)$ & $0$ & $-\frac92$ & $-\frac8{21}\sqrt{14}$ & $0$\\
(VI3), $i=2$ & $2(u-1)$ & $\frac1{16}(3u-7)(3u+1)(7u+2)$ & $-1$ & $-\frac92$ & $0$ & $0$\\
(VI3), $i=3$ & $-\frac{32u(3u+5)(5u+1)}{(u+1)^2}$ & $-\frac{(9u+7)(105u^3+22u^2+38u+3)}{u+1}$ & $-\frac7{16}$ & $0$ & $0$ & $64\sqrt2$\\\bottomrule
\end{tabular}
\end{table}

\begin{lemma}\label{l:curves}
The eight triples of Table~\ref{tab:curves} are admissible curves in the sense of Definition~\ref{d:curve}, for the polynomial $L$ of the respective point; the functions $\beta$, $b$ and the numbers $\varphi(0)$, $\varphi(1)$ are those of the table.
\end{lemma}

\begin{proof}
Relation \eqref{eq:curve} is read off from the first part of the table. For instance, in the first row
\[
P\,r\,(r+1)\,(r+L)=u(1-u)\cdot\bigl(-\tfrac32u\bigr)\cdot\bigl(-\tfrac12(3u-2)\bigr)\cdot\tfrac18(3u-2)(u-1)=-\tfrac3{32}\,u^2(1-u)^2(3u-2)^2,
\]
and in the last row the product is $-u^2(1-u)^2(3u+1)^2(5u+1)^2(9u+7)^2(9u^2+2u-3)^2/(8192(u+1)^6)=-\frac1{8192}(PH_*)^2$; here $16(u+1)^2+(u-1)(3u+1)^2(9u+7)=(9u^2+2u-3)^2$. Each $r$ is a product of factors that have a constant sign on $(0,1)$, with an odd number of negative ones, so that $r<0$ there; the only poles are at $u=-1$; and the values at the ends are those of the table, the zeros at $u=0$ (rows $i=1$) and at $u=1$ (last row) being simple, with $r'(0)=-\frac32,-\frac34,-\frac92$ and $r_*'(1)=4$. The functions $\beta$ and $b$ are computed from \eqref{eq:beta} and Lemma~\ref{l:div}(iii). The three polynomials are
\[
L=\tfrac18(u+2)(3u+1),\qquad L=\tfrac1{16}(u+3)(5u+4),\qquad L=\tfrac1{32}(7u+2)(9u+7),
\]
with $L-1=\frac18(u+3)(3u-2)$, $\frac1{16}(u+4)(5u-1)$, $\frac1{32}(7u+9)(9u-2)$ and $L'=\frac18(6u+7)$, $\frac1{16}(10u+19)$, $\frac1{32}(126u+67)$. In the first row, $r'=-\frac32$ and $r(r+1)=\frac34u(3u-2)$, so that
\[
\beta=\frac{u(1-u)(3u-2)\cdot\bigl(-\frac32\bigr)}{\frac34u(3u-2)}=2(u-1),
\]
and
\begin{align*}
PHL'+\beta L(L-1)&=\tfrac18u(1-u)(3u-2)(6u+7)\\
&\qquad+\tfrac1{32}(u-1)(u+2)(3u+1)(u+3)(3u-2)\\
&=\tfrac1{32}(u-1)(3u-2)\bigl((u+2)(u+3)(3u+1)-4u(6u+7)\bigr)\\
&=\tfrac1{32}(u-1)(3u-2)\,(3u^3-8u^2-5u+6)\\
&=\tfrac1{32}(u-1)(3u-2)^2(u-3)(u+1),
\end{align*}
which is $b=\frac14(u-3)(u+1)(3u-2)$ times $L+r=\frac18(3u-2)(u-1)$. The other rows are computed in the same manner from the following data, in which $N=PHL'+\beta L(L-1)$; in every row $\beta=PHr'/(r(r+1))$ and $N=b\,(L+r)$ with the entries $H$, $r+L$, $\beta$, $b$ of Table~\ref{tab:curves}:
{\small
\[
\renewcommand{\arraystretch}{1.5}
\begin{array}{l|ccc}
 & r' & r(r+1) & N\\\hline
\text{(VI1)},\ i=1 & -\frac32 & \frac34u(3u-2) & \frac1{32}(u-3)(u-1)(u+1)(3u-2)^2\\
\text{(VI1)},\ i=2 & -\frac12 & \frac14u(u+2) & \frac3{32}(u-1)(u+2)^2(3u^2-6u-1)\\
\text{(VI1)},\ i=3 & -\frac12(u+1) & \frac1{16}(u-1)(u+1)^2(u+3) & \frac18u(u+3)^2(3u^2-u+1)\\
\text{(VI2)},\ i=1 & -\frac14(2u+3) & \frac1{16}u(u-1)(u+3)(u+4) & \frac1{64}(u+3)^2(u+4)^2(10u-1)\\
\text{(VI2)},\ i=2 & -\frac12(u+2) & \frac1{16}u(u+2)^2(u+4) & \frac1{32}(u-1)(u+4)^2(5u^2-8u-3)\\
\text{(VI3)},\ i=1 & -\frac92 & \frac94u(9u-2) & \frac7{512}(u-1)(9u-2)^2(7u^2-14u-9)\\
\text{(VI3)},\ i=2 & -\frac72 & \frac74u(7u+2) & \frac9{512}(u-1)(3u-7)(3u+1)(7u+2)^2
\end{array}
\]}
and, for the last row,
\begin{gather*}
r_*'=\frac{(3u+1)(3u+5)(9u^2+2u-3)}{8(u+1)^3},\\
r_*(r_*+1)=\frac{(u-1)(3u+1)^2(9u+7)(9u^2+2u-3)^2}{256(u+1)^4},\\
N=-\frac{u(5u+1)^2(9u+7)^2(105u^3+22u^2+38u+3)}{32(u+1)^3}.
\end{gather*}
The eight functions $\beta$ and $b$ so obtained are polynomials, or have their only pole at $u=-1$; hence they have no pole on $[0,1]$. Finally, \eqref{eq:phi} gives, with $L(0)=\frac14,\frac34,\frac7{16}$ for the three points and $L(1)=\frac92$ for the third,
\[
\frac{-2}{\sqrt{\frac32\cdot\frac14}}=-\frac43\sqrt6,\qquad\frac{12}{\sqrt{\frac34\cdot\frac34}}=16,\qquad\frac{-2}{\sqrt{\frac92\cdot\frac7{16}}}=-\frac8{21}\sqrt{14},\qquad\frac{H_*(1)}{\sqrt{4\cdot\frac92}}=\frac{384}{3\sqrt2}=64\sqrt2 .
\]
All these statements are verified again by the program of Section~\ref{s:code}.
\end{proof}

\subsection{The fields for the linear weights}\label{ss:base}
For a field of the form \eqref{eq:field}, Lemma~\ref{l:div} turns the equation $\dv(U,W)=\sum_jc_jg^{-j}$ into equations between functions of $u$, one for each power of $g$, because $u$ and $g$ are independent coordinates on $\Om$. With the conventions $K_j=0$ for $j\ge d$ and $M_j=0$ for $j=0$ and for $j\ge d$, the coefficient of $g^{-j}$ gives, for $0\le j\le d$,
\begin{multline}\label{eq:system}
PK_j'+\tfrac12P'K_j-\bigl(j-\tfrac12\bigr)PL'K_{j-1}-\bigl(j+\tfrac12\bigr)M_{j+1}+j(2L-1)M_j-\bigl(j-\tfrac12\bigr)L(L-1)M_{j-1}\\
-\frac{\epsilon_{j,0}}2\sum_ik_i\beta_i+\frac{\epsilon_{j,1}}2\sum_ik_ib_i=c_j ,
\end{multline}
where $\epsilon_{j,0}$ and $\epsilon_{j,1}$ are $1$ for $j=0$ and $j=1$, respectively, and $0$ otherwise, and $K_{-1}=0$.

\begin{proposition}\label{p:base}
Let $K_0=-32$, $K_0=30$ and $K_0=-1320-376/(u+1)$ at the first, second and third point, respectively, let $k_i$ be the constants in the column ``linear weight'' of Table~\ref{tab:const}, and let $c_0$, $c_1$ be the densities of Table~\ref{tab:par}. Then the field $(PK_0,0)+\sum_ik_i\La_i$ satisfies
\[
\dv\Bigl((PK_0,0)+\sum_ik_i\La_i\Bigr)=c_0+\frac{c_1}{g}\qquad\text{on }\Om .
\]
\end{proposition}

\begin{proof}
For $d=1$ the system \eqref{eq:system} consists of the two equations
\begin{equation}\label{eq:two}
PK_0'+\tfrac12P'K_0-\tfrac12\sum_ik_i\beta_i=c_0,\qquad-PL'K_0+\sum_ik_ib_i=2c_1 .
\end{equation}
At the first point $K_0=-32$, $L'=\frac18(6u+7)$ and $\frac12\sum_ik_i\beta_i=\frac{45}2(u-1)+\frac{15}2(u-1)+2u=32u-30$, so that the left side of the first equation is $-16(1-2u)-32u+30=14$. For the second equation, $-PL'K_0=4u(1-u)(6u+7)=-24u^3-4u^2+28u$ and
\[
\tfrac{45}8(u-3)(u+1)(3u-2)+\tfrac{15}8(u+2)(3u^2-6u-1)+\tfrac12(u+3)(3u^2-u+1)=24u^3-41u^2-\tfrac{107}2u+\tfrac{63}2,
\]
and the sum is $-45u^2-\frac{51}2u+\frac{63}2=-\frac32(5u-3)(6u+7)=2c_1$. 

At the second point $K_0=30$, $L'=\frac1{16}(10u+19)$ and $\frac12\sum_ik_i\beta_i=-11(2u+3)-8(u-1)=-30u-25$, so that the left side of the first equation is $15(1-2u)+30u+25=40=c_0$. For the second equation, $-PL'K_0=-\frac{15}8u(1-u)(10u+19)=\frac{75}4u^3+\frac{135}8u^2-\frac{285}8u$ and
\[
-\tfrac{11}8(u+3)(u+4)(10u-1)-(u+4)(5u^2-8u-3)=-\tfrac{75}4u^3-\tfrac{855}8u^2-\tfrac{963}8u+\tfrac{57}2,
\]
and the sum is $-90u^2-156u+\frac{57}2=-\frac32(6u-1)(10u+19)=2c_1$.

At the third point $K_0=-1320-376/(u+1)$, $K_0'=376/(u+1)^2$ and $L'=\frac1{32}(126u+67)$. From
\[
\frac{u(1-u)}{(u+1)^2}=-1+\frac3{u+1}-\frac2{(u+1)^2},\qquad\frac{1-2u}{u+1}=-2+\frac3{u+1},
\]
one obtains
\[
PK_0'+\tfrac12P'K_0=\frac{376\,u(1-u)}{(u+1)^2}-(1-2u)\Bigl(660+\frac{188}{u+1}\Bigr)=1320u-660+\frac{564}{u+1}-\frac{752}{(u+1)^2}.
\]
On the other hand $\frac12(k_1\beta_1+k_2\beta_2)=\frac{4095}2(u-1)+\frac{1365}2(u-1)=2730(u-1)$, and, since $u(3u+5)(5u+1)=(15u-2)(u+1)^2-6(u+1)+8$,
\[
\tfrac12k_3\beta_3=-\frac{94\,u(3u+5)(5u+1)}{(u+1)^2}=-1410u+188+\frac{564}{u+1}-\frac{752}{(u+1)^2}.
\]
Hence $\frac12\sum_ik_i\beta_i=1320u-2542+\frac{564}{u+1}-\frac{752}{(u+1)^2}$, and the left side of the first equation is $-660+2542=1882=c_0$. For the second equation,
{\footnotesize
\begin{align*}
-PL'K_0&=\tfrac14u(1-u)(126u+67)\bigl(165+\tfrac{47}{u+1}\bigr)=-\tfrac{10395}2u^3+\tfrac{3813}4u^2+\tfrac{9875}2u-\tfrac{2773}2+\frac{2773}{2(u+1)},\\
k_1b_1&=\tfrac{4095}{32}(9u-2)(7u^2-14u-9)=\tfrac{257985}{32}u^3-\tfrac{143325}8u^2-\tfrac{217035}{32}u+\tfrac{36855}{16},\\
k_2b_2&=\tfrac{1365}{32}(3u-7)(3u+1)(7u+2)=\tfrac{85995}{32}u^3-\tfrac{36855}8u^2-\tfrac{116025}{32}u-\tfrac{9555}{16},\\
k_3b_3&=-\frac{47\,(9u+7)(105u^3+22u^2+38u+3)}{8(u+1)}=-\tfrac{44415}8u^3+\tfrac{141}2u^2-\tfrac{5969}2u+\tfrac{10105}8-\frac{2773}{2(u+1)} .
\end{align*}}
The four terms with $u^3$ cancel, as do the two terms with $(u+1)^{-1}$, and the sum of the four lines is
\[
-\tfrac{85995}4u^2-\tfrac{67641}8u+\tfrac{12663}8=-\tfrac{21}8(65u-9)(126u+67)=2c_1 .
\]
The six identities of this proof are verified again by the program of Section~\ref{s:code}.
\end{proof}

\subsection{The fields for the weights of degree five}\label{ss:comp}
Let $V_S$ denote the weight $n^3(a_5n^2+a_4n+a_3)$ of the respective series of Theorem~\ref{t:B}, and let $c_0,\dots,c_5$ be its densities, computed from \eqref{eq:rec} at the point; $c_j$ has degree $2j$.

\begin{proposition}\label{p:comp}
For each of the three points there are functions $K_0,\dots,K_4$ and $M_1,\dots,M_4$ of $u$ and rational numbers $k_i=k_i[V_S]$, given in the column ``weight $V_S$'' of Table~\ref{tab:const}, such that the field \eqref{eq:field} with $d=5$ satisfies
\[
\dv(U,W)=\sum_{j=0}^{5}\frac{c_j[V_S](u)}{g^{\,j}}\qquad\text{on }\Om .
\]
The functions $K_1,\dots,K_4$ are polynomials of degrees $2,3,5,7$ and $M_1,\dots,M_4$ are polynomials of degrees $1,2,2,2$, with rational coefficients; $K_0$ is a constant at the first two points and a polynomial of degree one divided by $u+1$ at the third.
\end{proposition}

\begin{proof}
The functions $K_j$ and $M_j$ are those of Appendix~\ref{s:appendix}, and the numbers $k_i$ are those of Table~\ref{tab:const}; the functions $\beta_i$ and $b_i$ are those of Table~\ref{tab:curves}, and the densities $c_j=c_j[V_S]$ are those of Lemma~\ref{l:weights}, computed from the recursion \eqref{eq:rec} and evaluated at $z=z_0$. By Lemma~\ref{l:div}, the identity $\dv(U,W)=\sum_jc_jg^{-j}$ is equivalent to the six equations \eqref{eq:system} with $d=5$, namely
\begin{align*}
j=0:&\quad PK_0'+\tfrac12P'K_0-\tfrac12M_1-\tfrac12\textstyle\sum_ik_i\beta_i=c_0,\\
j=1:&\quad PK_1'+\tfrac12P'K_1-\tfrac12PL'K_0-\tfrac32M_2+(2L-1)M_1+\tfrac12\textstyle\sum_ik_ib_i=c_1,\\
j=2:&\quad PK_2'+\tfrac12P'K_2-\tfrac32PL'K_1-\tfrac52M_3+2(2L-1)M_2-\tfrac32L(L-1)M_1=c_2,\\
j=3:&\quad PK_3'+\tfrac12P'K_3-\tfrac52PL'K_2-\tfrac72M_4+3(2L-1)M_3-\tfrac52L(L-1)M_2=c_3,\\
j=4:&\quad PK_4'+\tfrac12P'K_4-\tfrac72PL'K_3+4(2L-1)M_4-\tfrac72L(L-1)M_3=c_4,\\
j=5:&\quad-\tfrac92PL'K_4-\tfrac92L(L-1)M_4=c_5 .
\end{align*}
Each of them is an identity between polynomials in $u$ of degree at most ten with rational coefficients (at the third point, after multiplication by $(u+1)^2$). All eighteen identities hold; they are verified in exact rational arithmetic by the program of Section~\ref{s:code}, which also evaluates the identity $\dv(U,W)=\sum_jc_jg^{-j}$ at rational points directly from the definition \eqref{eq:div}. For instance, at the first point the last equation reads \[
-\tfrac9{16}(6u+7)\,u(1-u)\,K_4-\tfrac9{128}(u+2)(3u+1)(u+3)(3u-2)\,M_4=c_5 ,
\]
in which both $K_4$ and $M_4$ carry the factor $9448636155$ and $M_4$ is divisible by $6u+7$.

The functions were found as follows. Taking for $K_j$ and $M_j$ polynomials of degrees at most $2j+3$ and $2j+2$ (divided by $u+1$, and of degrees larger by one, at the third point), the six equations become a system of linear equations over $\Q$ in the coefficients and in the numbers $k_i$, which is solved by exact elimination. The system has solutions that differ by fields with vanishing divergence, but the numbers $k_i$ are the same for all of them.
\end{proof}

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{2.0}
\caption{The constants $k_i$ of the linear weights (Proposition~\ref{p:base}) and the constants $k_i[V_S]$ of the weights of degree five (Proposition~\ref{p:comp}).}\label{tab:const}
\begin{tabular}{@{}l c c@{}}\toprule
 & linear weight, $k_i$ & weight $V_S$, $k_i[V_S]$\\\midrule
(VI1), $i=1$ & $\dfrac{45}{2}$ & $\dfrac{41788799387505}{468512}$\\
(VI1), $i=2$ & $\dfrac{15}{2}$ & $\dfrac{13929599795835}{468512}$\\
(VI1), $i=3$ & $\dfrac{1}{2}$ & $\dfrac{76161050172299}{1405536}$\\
(VI2), $i=1$ & $-\dfrac{11}{2}$ & $\dfrac{63598793902823201}{98784}$\\
(VI2), $i=2$ & $-2$ & $-\dfrac{1571687254087109}{24696}$\\
(VI3), $i=1$ & $\dfrac{4095}{2}$ & $-\dfrac{18685116737251817069822325}{11552}$\\
(VI3), $i=2$ & $\dfrac{1365}{2}$ & $-\dfrac{6228372245750605689940775}{11552}$\\
(VI3), $i=3$ & $\dfrac{47}{8}$ & $-\dfrac{1389285502861976112417106729}{121296000}$\\
\bottomrule
\end{tabular}
\end{table}

\section{Proofs of the theorems}\label{s:proofs}
Let $V$ be one of the six weights, and let $(b,\kappa,m)$, $h$, $w$, $z_0$, $R$, $L$ be the data of its point in Table~\ref{tab:par}. The hypothesis $|w|(1+|h|)^3<1$ of Proposition~\ref{p:double} holds by the last column of the table. By \eqref{eq:reduce}, Lemma~\ref{l:weights} and the flux lemma applied to the field of Proposition~\ref{p:base} or of Proposition~\ref{p:comp}, whose curves are admissible by Lemma~\ref{l:curves} and whose coefficients $K_j$, $M_j$ are smooth on $[0,1]$,
\begin{equation}\label{eq:final}
\sum_{n=0}^{\infty}V(n)\frac{T_n(b,\kappa^2)^3}{m^n}=\frac{R}{\pi^2}\int_0^1\!\!\int_0^\infty\Bigl(\sum_j\frac{c_j[V]}{g^{\,j}}\Bigr)\frac{\dd x\,\dd u}{Z}=\frac R\pi\sum_ik_i[V]\,\bigl(\varphi_i(1)-\varphi_i(0)\bigr) .
\end{equation}
By the second part of Table~\ref{tab:curves} the right side is
\begin{equation}\label{eq:three}
\frac{6\sqrt3}{11}\cdot\frac{4\sqrt6}{3}\,\frac{k_1}{\pi}=\frac{24\sqrt2}{11\pi}\,k_1,\qquad-\frac{10\sqrt5}{21}\cdot16\,\frac{k_1}{\pi}=-\frac{160\sqrt5}{21\pi}\,k_1,\qquad\frac{108}{95\pi}\Bigl(64\sqrt2\,k_3+\frac{8\sqrt{14}}{21}\,k_1\Bigr)
\end{equation}
at the three points, respectively.

\begin{proof}[Proof of Theorem~\ref{t:A}]
Insert the constants of the linear weights from Table~\ref{tab:const} into \eqref{eq:three}: $\frac{24}{11}\cdot\frac{45}2=\frac{540}{11}$; $\frac{160}{21}\cdot\frac{11}2=\frac{880}{21}$; and $\frac{108}{95}\cdot64\cdot\frac{47}8=\frac{432\cdot94}{95}$, $\frac{108}{95}\cdot\frac8{21}\cdot\frac{4095}2=\frac{432\cdot195}{95}$. These are \eqref{eq:VI1}, \eqref{eq:VI2} and \eqref{eq:VI3}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:B}]
The weights $V_S$ vanish at $n=0$, so that the sums may start at $n=1$. Insert the constants $k_i[V_S]$ of Table~\ref{tab:const} into \eqref{eq:three}. At the first point $468512=2^5\cdot11^4$ and $\frac{24}{11}\cdot\frac{41788799387505}{2^5\cdot11^4}=\frac{3\cdot41788799387505}{4\cdot11^5}=\frac{125366398162515}{644204}$, which is \eqref{eq:VI1S}. At the second point $98784=2^5\cdot3^2\cdot7^3$ and $\frac{160}{21}\cdot\frac{63598793902823201}{2^5\cdot3^2\cdot7^3}=\frac{5\cdot63598793902823201}{3^3\cdot7^4}=\frac{317993969514116005}{64827}$, which is \eqref{eq:VI2S}. At the third point the two products are
\begin{align*}
\frac{108\cdot64}{95}\,k_3[V_S]&=-\frac{9\cdot2778571005723952224834213458}{30008125},\\
\frac{108\cdot8}{95\cdot21}\,k_1[V_S]&=-\frac{9\cdot2335639592156477133727790625}{30008125},
\end{align*}
which is \eqref{eq:VI3S}. The three reductions of fractions are part of the program of Section~\ref{s:code}.
\end{proof}

\section{Remarks}\label{s:remarks}
The remarks of this section are not used in the proofs.

\begin{remark}[Ratios of the constants]\label{r:ratios}
At the first and at the third point one has $k_1=3k_2$ for both weights, so that the first two curves enter only through the field $3\La_1+\La_2$. At the first two points one curve carries the flux; the value of the companion is therefore a rational multiple of the value of the series with the linear weight, namely $k_1[V_S]/k_1$ times it. At the third point two curves with different square roots carry flux, and the two series are not proportional over $\Q$.
\end{remark}

\begin{remark}[The surface]\label{r:surface}
The equation $y^2=u(1-u)\,x(x+1)\,(x+L(u))$ defines a double plane branched along four lines and a conic. On a curve $x=r(u)$ that satisfies \eqref{eq:curve} the right side is $-\delta$ times a square, so that the curve splits on the double plane into two components that are exchanged by complex conjugation; the logarithmic field of Definition~\ref{d:curve} is the real form of the differential of the third kind with poles along these two components. This is the same geometric picture as for the series with $\binom{2n}{n}T_n(b,c)^2$ in \cite{MP6}, where the plane is branched along six lines.
\end{remark}

\begin{remark}[Finding the curves]\label{r:search}
For a given polynomial $L$, relation \eqref{eq:curve} with $r$ of small degree is a finite problem: $r$, $r+1$ and $r+L$ must share their zeros of odd order with $P$ and with each other in such a way that the product is a square. The first part of Table~\ref{tab:curves} shows the pattern; the last curve of the table is the only one that is not a polynomial, and it was found in \cite{Atlas} by an ansatz with a factor $(u+1)^2$ in the denominator.
\end{remark}

\section{Code and reproducibility}\label{s:code}
The computations referred to in the text are collected in a package archived on Zenodo, \doi{10.5281/zenodo.25640132}, together with the programs of the other papers of this series; the folder of the present paper is \texttt{07\_Type\_VI}. The program requires Python~3 with SymPy and mpmath. It ends with the line \texttt{ALL CHECKS PASSED}, and a failed check stops it with the name of the statement.

\smallskip\noindent
\emph{The program} \texttt{verify\_vi.py} (about eighty seconds; about twenty-five seconds with the option \texttt{--quick}, which omits Proposition~\ref{p:comp}). Block~1 sums the six series numerically and compares them with their constants to forty digits. Block~2 verifies the identities \eqref{eq:Dm}, \eqref{eq:Dp} and the other rational identities of Section~\ref{s:double}, and the inequalities of Table~\ref{tab:par}. Block~3 verifies Lemma~\ref{l:div}, parts (i) and (ii) for arbitrary functions and part (iii) for the eight curves, and all statements of Lemma~\ref{l:curves}. Block~4 computes the densities from the recursion \eqref{eq:rec}, verifies Proposition~\ref{p:base}, checks that the linear system determines the constants of the linear weights uniquely, solves the linear systems of Proposition~\ref{p:comp} and verifies the solutions by substitution; it writes the file \texttt{certificates\_vi.json}. Block~5 computes the numbers \eqref{eq:phi} and the values \eqref{eq:three} in exact arithmetic and compares them with the constants of Theorems~\ref{t:A} and~\ref{t:B}.

\smallskip\noindent
The statements proved by computation are the following: the identities \eqref{eq:Dm} and \eqref{eq:Dp}; the entries of Tables~\ref{tab:par} and~\ref{tab:curves}; the polynomial identities \eqref{eq:two} at the second and third point; Proposition~\ref{p:comp}; and the reductions of fractions in the proof of Theorem~\ref{t:B}. Everything else is proved in the text.

\section{Provenance statement}\label{s:provenance}
The following statement describes the contributions of the two authors, the use of AI systems and the checks that were carried out.

\smallskip\noindent\emph{Contributions.} V.M. computed the relations between the three companions and their linear series, in a normalisation that was conditional on \cite{ND}, and checked them numerically. The audit carried out by S.P.M. added the proofs in the framework of fluxes, which follows \cite{Atlas} for the linear weights, the flux lemma for poles of arbitrary order, the recursion for the densities and the vector fields of the companions.

\smallskip\noindent\emph{Use of AI systems.} V.M. used ChatGPT and Codex (OpenAI) extensively for mathematical exploration, proof development, numerical verification, programming and revision. S.P.M. used Claude (Anthropic) for the independent audit of the arguments, for working out and writing the detailed proofs of the present version, for the verification programs and for the preparation of the manuscript.

\smallskip\noindent\emph{Verification.} All identities between rational functions, including the eighteen equations for the fields of the companions, were verified in exact arithmetic by the program \texttt{verify\_vi.py}, written during the audit; every series was compared numerically with its closed form. The authors are responsible for the content.

\appendix
\section{The fields of Proposition~\ref{p:comp}}\label{s:appendix}
The functions $K_0,\dots,K_4$ and $M_1,\dots,M_4$ of Proposition~\ref{p:comp} are listed here for the three points; together with the constants $k_i[V_S]$ of Table~\ref{tab:const} they determine the field \eqref{eq:field} with $d=5$. The same data are contained in the file \texttt{certificates\_vi.json} of the code package (Section~\ref{s:code}), from which this appendix is generated.

\subsection*{The point (VI1)}
{\small
\begin{align*}
K_0&=-\frac{198434774570947}{175692},\\
K_1&=\frac{1}{1405536}\bigl(418379549373135\,u^{2}-792903426501843\,u+26112564553304224\bigr),\\
K_2&=\frac{1}{937024}\bigl(25015589485940520\,u^{3}+15238948942806045\,u^{2}-37951687030391129\,u\\
&\qquad-5544505633271163\bigr),\\
K_3&=\frac{15}{7496192}\bigl(2695580779320000\,u^{5}-7838411857560000\,u^{4}-7754303595032928\,u^{3}\\
&\qquad+23423748516352427\,u^{2}+12570281910637234\,u-8572143257799525\bigr),\\
K_4&=\frac{9448636155}{59969536}\bigl(-48600000\,u^{7}-129600000\,u^{6}-21060000\,u^{5}+149436000\,u^{4}\\
&\qquad+11859105\,u^{3}-124888782\,u^{2}-10415743\,u+46416732\bigr),\\
M_1&=\frac{7}{175692}\bigl(39845671368870\,u+77092231763447\bigr),\\
M_2&=\frac{1}{117128}\bigl(-635769115752720\,u^{2}-616147074518330\,u+276492090598827\bigr),\\
M_3&=\frac{15}{937024}\bigl(778357483462848\,u^{2}+342361508164562\,u-714500894143493\bigr),\\
M_4&=\frac{9448636155}{7496192}\bigl(-2129730\,u^{2}+1015973\,u+4084101\bigr).
\end{align*}}

\subsection*{The point (VI2)}
{\small
\begin{align*}
K_0&=\frac{74871949012692035}{24696},\\
K_1&=\frac{1}{49392}\bigl(-82614996186979250\,u^{2}+30524296115080218580\,u\\
&\qquad+41348192649617454249\bigr),\\
K_2&=\frac{1}{790272}\bigl(-1719051224234275371750\,u^{3}-4442919961273844918205\,u^{2}\\
&\qquad-4334094521970500247117\,u-2444356417974562617620\bigr),\\
K_3&=\frac{5}{3161088}\bigl(1082656331771056128000\,u^{5}+5351807732774728550400\,u^{4}\\
&\qquad+9579144048487310520180\,u^{3}+8843074416199777552135\,u^{2}\\
&\qquad+5795504837600198510489\,u+843546786154047875554\bigr),\\
K_4&=\frac{38228698855}{1204224}\bigl(-11197440000\,u^{7}-86966784000\,u^{6}-261696614400\,u^{5}\\
&\qquad-389916426240\,u^{4}-332264913314\,u^{3}-201169942339\,u^{2}-51227124347\,u\\
&\qquad+21663716280\bigr),\\
M_1&=\frac{10}{3087}\bigl(-3304599847479170\,u-10790229736494157\bigr),\\
M_2&=\frac{1}{16464}\bigl(994160555829547660\,u^{2}+3004408935614395504\,u\\
&\qquad+4208836883690920725\bigr),\\
M_3&=\frac{5}{197568}\bigl(-38761447547206611000\,u^{2}-80623101903368426630\,u\\
&\qquad-20257205577029679407\bigr),\\
M_4&=\frac{38228698855}{75264}\bigl(4416596620\,u^{2}+8395443208\,u+7428297\bigr).
\end{align*}}

\subsection*{The point (VI3)}
{\small
\begin{align*}
K_0&=\frac{1}{72019500}\bigl(624356639490146136204353850669\,u\\
&\qquad+677149488598901228476203906371\bigr)\cdot\frac1{u+1},\\
K_1&=\frac{1}{329232000}\bigl(-6003088116926148025478041346901\,u^{2}\\
&\qquad+1628523949834314071075401954409673\,u\\
&\qquad+1708495555560643736071324780669600\bigr),\\
K_2&=\frac{1}{6145664000}\bigl(-363077366675448861658234399762077318\,u^{3}\\
&\qquad-502654165717990158147454606076806107\,u^{2}\\
&\qquad-337531589657932251383856867837626597\,u\\
&\qquad-158904552876649294727717088732714477\bigr),\\
K_3&=\frac{3}{196661248000}\bigl(13727674392159861670761436904906760000\,u^{5}\\
&\qquad+25336123507040196304509475515738552000\,u^{4}\\
&\qquad+24151810329316203355133949302912897910\,u^{3}\\
&\qquad+18888361871629465471656403340379848155\,u^{2}\\
&\qquad+8271963579456335261999955453525748420\,u\\
&\qquad-402290990421522988524818711414511381\bigr),\\
K_4&=\frac{2752969712510710671}{899022848000}\bigl(-73696948272019800000\,u^{7}-179428223265454800000\,u^{6}\\
&\qquad-210064896412387380000\,u^{5}-195924554145215532000\,u^{4}\\
&\qquad-143692807511424794805\,u^{3}-44287696457812126746\,u^{2}\\
&\qquad+6130501806664545971\,u+3017368095513363036\bigr),\\
M_1&=\frac{1}{72019500}\bigl(-1334019581539144005661786965978\,u\\
&\qquad-6501829377481823436865200311689\bigr),\\
M_2&=\frac{1}{192052000}\bigl(308661017315364099761528190610188\,u^{2}\\
&\qquad+335695932562710151292896460642080\,u\\
&\qquad+330435551006842673645351184689913\bigr),\\
M_3&=\frac{3}{1229132800}\bigl(-15304115556760091818664436649062012\,u^{2}\\
&\qquad-9576970682703647069868255070911984\,u\\
&\qquad-2196211542444420951339360901827035\bigr),\\
M_4&=\frac{2752969712510710671}{28094464000}\bigl(1504238354999510130\,u^{2}+800022703917703139\,u\\
&\qquad+79723537443243\bigr).
\end{align*}}

\end{document}